\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\SO}{\mathrm{SO}}
\title{A below-threshold defining Higgs mode at the\\ five-dimensional Weinkove shrinker}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the scalar linearization in the real defining representation of
$\SO(5)$ about the five-dimensional Weinkove Yang--Mills shrinker with zero
background Higgs field. In unscaled similarity variables its autonomous
limiting generator is a covariant Gaussian Ornstein--Uhlenbeck operator.
We identify the entire simultaneous-rotation defining isotype as a
two-channel radial system, determine its Friedrichs form, and prove
that its spectral bottom $\lambda_{\rm def}$ satisfies
$0<\lambda_{\rm def}<19/200<1/8$. The upper bound follows from a smooth
physical trial field and two independently reproducible rational
integral certificates including the full radial tail. In particular,
a uniform decay exponent $1/8$ fails on this scalar isotype. This is a
linear, representation-specific result, not a coupled nonlinear
stability statement.
\end{abstract}

\section{The scalar question and true background}
The connection shrinker of Weinkove \cite{weinkove}, in the conventions
of Greilhuber and Wallauch \cite[Section 1, equations (4), (6)--(8)]{gw},
has profile
\begin{equation}\label{bg}
 \sigma_j(x)=xe_j^\top-e_jx^\top,\qquad
 W_j(x)=\frac{\sigma_j(x)}{a|x|^2+b},\qquad
 a=\frac{\sqrt6}{4},\quad b=9-\frac{7\sqrt6}{2}>0 .
\end{equation}
Here $e_j$ are the five coordinate vectors. The physical evolving
connection is $A_j(t,x)=(T-t)^{-1/2}W_j(x/\sqrt{T-t})$.
The scalar field investigated here takes values in the real defining
representation, not the adjoint one-form representation of the
primary mode-stability theorem \cite{gw}. The question is whether a
scalar uniform decay estimate with exponent $1/8$ can hold even on the
defining isotype of the true background \eqref{bg}. We do not rescale
the constant $b$ in the denominator and do not impose an artificial
radial boundary.

For the gauge law $A^g=g^{-1}Ag+g^{-1}\dd g$, the defining field
transforms as $\Phi^g=g^{-1}\Phi$. Direct differentiation gives
\[
 (\partial_j+A_j^g)(g^{-1}\Phi)=g^{-1}(\partial_j+A_j)\Phi .
\]
Thus $D_j=\partial_j+A_j$, with this sign for the connection.
We use the covariant scalar heat equation
\[
 D_t\Phi=\sum_{j=1}^{5}D_j^2\Phi-\nabla U(\Phi),
 \qquad U(\Phi)=\frac{\lambda}{4}(|\Phi|^2-v_*^2)^2 .
\]
At $\Phi=0$ its Hessian is $-\lambda v_*^2 I$. The scalar current in
the connection equation is quadratic in $\Phi,D\Phi$; first
variations of $A$ acting on the zero background field also vanish.
Consequently the scalar linear block is decoupled. The temporal
gauge term on the right of the ordinary time equation is
$-A_0\Phi$. At the shrinker, the moving gauge of \cite{gw} has
$A_0=0$: the divergence of $W$ vanishes and the contracted
commutator of the background connection with itself is zero.
Indeed $\sum_j\partial_j\sigma_j=0$ and
$\sum_jx_j\sigma_j=0$, so differentiation of the radial denominator
does not change the divergence identity.

Let $\tau=-\log(T-t)$, $\xi=x/\sqrt{T-t}$ and transport the scalar
\emph{without} a power prefactor. In this paragraph write
$D_j=\partial_{\xi_j}+W_j(\xi)$. The chain rule is
$\partial_t=e^\tau(\partial_\tau+\xi\cdot\nabla_\xi/2)$, and each
physical covariant spatial derivative becomes $e^{\tau/2}D_j$.
Hence the scalar linearized equation in these variables is
\begin{equation}\label{evol}
 \partial_\tau\phi
 =\left(\sum_jD_j^2-\tfrac12\xi\cdot\nabla_\xi\right)\phi
   +e^{-\tau}\lambda v_*^2\phi .
\end{equation}
There is no one-form scaling term $-\phi/2$. The last term in
\eqref{evol} decays and is omitted only for the autonomous limit.
Below we write $x$ for $\xi$.

Put $\rho(x)=e^{-|x|^2/4}$. In $\mathcal H=L^2(\R^5,\rho\dd x;\R^5)$,
skew symmetry of $W_j$ gives $D_j^*=-D_j+x_j/2$. In view of
$\sum_jx_jW_j=0$, the limiting operator in \eqref{evol} is $-H$, where
\begin{equation}\label{form}
 H=\sum_j D_j^*D_j,\qquad
 \mathcal Q[\phi]=\int_{\R^5}\rho\sum_j|D_j\phi|^2\dd x .
\end{equation}
Here $H$ is the nonnegative self-adjoint operator for the closure of
the displayed form on $C_c^\infty$. Since $W$ is bounded, its form
norm is equivalent to the usual Gaussian first-order Sobolev norm.
Cutoff and local smoothing show that compact smooth fields are a
core. Complexification leaves the bounds unchanged.

\section{The full defining isotype}
The simultaneous rotation $g\in\SO(5)$ acts by
$(U_g\phi)(x)=g\phi(g^{-1}x)$. Equation \eqref{bg} is equivariant
under this action, which preserves both the norm and \eqref{form}.
Let $\mathcal H_{\rm def}$ be the closed isotypic component of
the defining representation under $U_g$.
\begin{theorem}\label{main}
The restriction of $H$ to $\mathcal H_{\rm def}$ has compact
resolvent and spectral bottom $\lambda_{\rm def}$ satisfying
\[
 0<\lambda_{\rm def}<\frac{19}{200}<\frac18 .
\]
For this restriction there is no constant $C<\infty$ such that
$\|e^{-sH}f\|\le Ce^{-s/8}\|f\|$ for every $s\ge0$ and
$f\in\mathcal H_{\rm def}$.
\end{theorem}

We prove the theorem through the exact radial form.
Write $x=rn$ with $n\in S^4$ and normalize the spherical measure.
The defining multiplicity in $L^2(S^4;\R^5)$ is two:
Frobenius reciprocity on $\SO(5)/\SO(4)$ identifies it with the
dimension of $\SO(4)$-equivariant endomorphisms of the defining
fiber. The fiber restricted to the stabilizer is the orthogonal
sum of the irreducible standard four-vector and the trivial line,
both absolutely irreducible. The corresponding commutant is
two-dimensional. Explicit intertwiners are $v\mapsto v$ and
$v\mapsto P_nv$, where $P_n=nn^\top$. These span the multiplicity
space; no pointwise-evaluation assumption about arbitrary
$L^2$ fields is used. For each fixed unit vector $v\in\R^5$,
choose
\[
 E_0(n)=v,\qquad E_2(n)=\tfrac12(5P_nv-v).
\]
Since $\int_{S^4}P_n=I/5$, these fields are orthonormal. In fact
their scalar products for different vectors $v,w$ are zero across
the two channels, and equal $v\cdot w$ within either channel.
The second field is a degree-two spherical harmonic: the homogeneous
polynomial $5xx^\top-r^2I$ is harmonic. The associated eigenvalues
of $-\Delta_{S^4}$ are $0$ and $10$.

For a radial pair $f=(f_0,f_2)^\top$ put
\[
 \phi=f_0E_0+f_2E_2=\alpha v+\beta P_nv,\qquad
 \alpha=f_0-\tfrac12 f_2,\quad \beta=\tfrac52 f_2,\quad
 u=\frac{r^2}{ar^2+b}.
\]
Set $E_j^{\rm tan}=e_j-n_jn$. Then
$\sum_j n_jE_j^{\rm tan}=0$, $\sum_jn_jW_j=0$ and
$W_j=(u/r)(n(E_j^{\rm tan})^\top-E_j^{\rm tan}n^\top)$.
The covariant radial derivative is $\partial_r\phi$; its cross
term with the tangential derivatives vanishes on summing over $j$.
The tangential part of $D_j\phi$ is exactly
\begin{equation}\label{squares}
 \frac1r\left\{
 [\beta-u(\alpha+\beta)]E_j^{\rm tan}(n\cdot v)
 +[\beta+u\alpha]\,n(E_j^{\rm tan}\cdot v)\right\}.
\end{equation}
This follows by differentiating $P_n$ and applying $W_j$ to
$\alpha v+\beta P_nv$. The two vectors in braces are orthogonal.
Using $\sum_j|E_j^{\rm tan}|^2=4$,
$\sum_j(E_j^{\rm tan}\cdot v)^2=1-(n\cdot v)^2$ and
$\int(n\cdot v)^2=1/5$, the angular quadratic form after factoring
out $r^{-2}$ is
\begin{align}
 f^\top C(u)f&=\frac45
   \big\{[\beta-u(\alpha+\beta)]^2+[\beta+u\alpha]^2\big\},\\
 C(u)&=\begin{pmatrix}
 8u^2/5&6u^2/5\\
 6u^2/5&10-10u+17u^2/5
 \end{pmatrix},\qquad
 \det C(u)=4u^2(u-2)^2 .\label{matrix}
\end{align}
For comparison, a direct expansion of the covariant squares gives
$\sum_j-\sigma_j^2=r^2(I+3P_n)$ and
$\sum_j\sigma_j\partial_j(P_nv)=5P_nv-v$.
In the basis $E_0,E_2$ the projection $P_n$ has matrix
$\frac15\left(\begin{smallmatrix}1&2\\2&4\end{smallmatrix}\right)$.
Thus the term $-2\sum_jW_j\partial_j$ contributes $-10u/r^2$
in the $E_2$ channel, confirming the sign in \eqref{matrix}.

The full isotype is the orthogonal sum of five equivalent copies of
the radial two-channel problem. With the common sphere-area factor
suppressed, its form and norm are
\begin{equation}\label{radial}
 Q[f]=\int_0^\infty e^{-r^2/4}
   (r^4|f'|^2+r^2 f^\top C(u)f)\dd r,\qquad
 N[f]=\int_0^\infty e^{-r^2/4}r^4|f|^2\dd r .
\end{equation}

\section{The inherited radial domain and positivity}
The unitary map $f\mapsto z=r^2e^{-r^2/8}f$ converts the radial
operator into the Friedrichs realization of
\begin{equation}\label{halfline}
 -\frac{\dd^2}{\dd r^2}
   +\frac{2I+C(u)}{r^2}+
       \left(\frac{r^2}{16}-\frac54\right)I .
\end{equation}
To see the shift, let $w=r^2e^{-r^2/8}$. The transformed kinetic
form on compact smooth pairs away from zero is
$\int(|z'|^2+(w''/w)|z|^2)\dd r$ by integration by parts, with
$w''/w=2/r^2-5/4+r^2/16$.
The correction $(C(u)-C(0))/r^2$ is bounded because both
$u/r^2$ and $u^2/r^2$ are bounded. The diagonal inverse-square
terms from $2I+C(0)$ are $2/r^2$ and $12/r^2$.

The Friedrichs domain is exactly the one inherited from the
five-dimensional form, not an arbitrary boundary condition.
Projection onto the isotype is an average of rotations against
its character, bounded in the invariant form norm; it preserves
smooth compact support with bounded derivatives. Such projected
fields therefore approximate all inherited form vectors.
An additional radial cutoff removing $r<\epsilon$ has
derivative of order $\epsilon^{-1}$ on $[\epsilon,2\epsilon]$.
For each bounded smooth projected field its extra radial energy is
$O(\epsilon^{-2}\int_\epsilon^{2\epsilon}r^4\dd r)
=O(\epsilon^3)$, and the removed norm and energy vanish.
Consequently compact smooth radial pairs supported away from zero
are a form core. The transformation leading to \eqref{halfline}
is an equality on that core and extends to its closure.

The confining potential $r^2/16$ gives compact embedding of the
radial form domain into $L^2(\dd r)$: the diagonal positive
inverse-square terms and derivative are controlled by the shifted
form norm; the bounded matrix correction does not change that
control. Rellich compactness on finite intervals and the $r^2$
tail estimate give compactness globally. The finite number of
copies therefore has compact resolvent. The form is nonnegative
by \eqref{form}.

It is strictly positive in the spectral sense. Otherwise the
compact resolvent would give a nonzero zero-energy eigenfield,
hence $D_j\phi=0$ weakly for all $j$. Local elliptic regularity for
$H\phi=0$ makes $\phi$ smooth. For the curvature
$F_{ij}=[D_i,D_j]$ the origin gives
\[
 F_{ij}(0)=\frac2b(e_i e_j^\top-e_j e_i^\top).
\]
The common kernel of these skew rotations is zero. A parallel
field satisfies $F_{ij}\phi=0$ and thus $\phi(0)=0$.
Uniqueness of parallel transport along line segments forces
$\phi\equiv0$, a contradiction. This proves the positive lower
inequality in Theorem \ref{main}, without asserting a numerical
positive lower bound.

\section{A smooth trial and complete integral certificates}
Take
\[
 f_0=1,\qquad f_2=-h,\qquad h(r)=\frac{5r^2}{4(1+r^2)} .
\]
The corresponding Cartesian field is
\[
 \phi(x)=v-\frac{5(5x(x\cdot v)-r^2v)}{8(1+r^2)} .
\]
It is smooth everywhere, bounded with bounded first derivatives,
and is an actual Gaussian form vector by smooth cutoff
approximation. The Rayleigh principle gives
$\lambda_{\rm def}\le Q[f]/N[f]$. We now certify the upper bound
without treating a truncated radial interval as the operator.

Define $X=\beta-u(1-2h)$ and $Y=\beta+u(1+h/2)$ with
$\beta=-5h/2$. Direct substitution in \eqref{squares} yields
\begin{align}
 Q[f]&=\int_0^\infty e^{-r^2/4}
  \left\{\frac{25r^6}{4(1+r^2)^4}
          +\frac{4r^2}{5}(X^2+Y^2)\right\}\dd r,\label{trialQ}\\
 N[f]&=\int_0^\infty e^{-r^2/4}r^4(1+h^2)\dd r.\label{trialN}
\end{align}
Equivalently the angular factor is
\[
 f^\top C f=\tfrac85u^2-\tfrac{12}5u^2h+
       (10-10u+\tfrac{17}5u^2)h^2 .
\]
We give both certificates in reproducible detail. All bounds
below are exact rational arithmetic. The accompanying two
standard-library Python scripts implement the interval
rules and compare integers, without floating-point operations.

\subsection{Signed-polynomial certificate}
Use cells $[l,r]$ of width $1/200$ on $[0,12]$.
For $S=10^{16}$ and $p=\lfloor\sqrt{6S^2}\rfloor$ (integer
square root), $p/S\le\sqrt6<(p+1)/S$. This gives positive
bounds $a_-,a_+,b_-,b_+$ on $a,b$. In a cell use
\[
 u_-=\frac{l^2}{a_+l^2+b_+},\qquad
 u_+=\frac{r^2}{a_-r^2+b_-},\qquad h_-=h(l),\quad h_+=h(r).
\]
The bounds follow from monotonicity of $z/(az+b)$ in $z=r^2$
and monotonicity of $h$. The angular upper bound is
\[
 A_+=\tfrac85u_+^2-\tfrac{12}5u_-^2h_-
       +(10-10u_-+\tfrac{17}5u_+^2)h_+^2 .
\]
The coefficient of $h_+^2$ is positive, as checked by rational
comparison in each cell (the exact quadratic has negative
discriminant). Thus this upper bound includes the negative
cross term with the correct enclosure. The radial contribution
is bounded above by $25r^6/[4(1+l^2)^4]$.

For a point $x\in[0,12]$, put $y=x^2/256\le9/16$.
The alternating exponential series through degree 11 is a lower
bound for $e^{-y}$ and through degree 10 an upper bound.
Outward floor/ceiling to the grid $10^{-12}$ and six successive
outward squarings bound $\rho(x)$. Denote the resulting bounds
$\rho_-(x),\rho_+(x)$. The numerator cell upper bound uses
$\rho_+(l)$, the rightmost radial powers, and $A_+$:
\[
 (r-l)\rho_+(l)\left(\frac{25r^6}{4(1+l^2)^4}+r^2A_+\right).
\]
The denominator cell lower bound is
$(r-l)\rho_-(r)l^4(1+h_-^2)$.
Sum after outward rounding each term to the same grid.

On the tail $r\ge12$, one has $u<5/3$, $h\le5/4$,
$r^4(h')^2<1$, and $f^\top C f<36$ by discarding the two
negative contributions and inserting these bounds.
Writing $s=r-12$ gives
$\rho(r)<2^{-36}e^{-6s}$; the numerator tail is at most
\[
 2^{-36}\left(\frac{1+36\cdot12^2}{6}
 +\frac{72\cdot12}{36}+\frac{72}{216}\right).
\]
The omitted denominator tail is nonnegative.
The resulting outward-rounded total inequalities are
\begin{equation}\label{cert1}
 Q[f]\le\frac{4411512025707}{10^{12}},\qquad
 N[f]\ge\frac{4639859675453}{10^{11}},\qquad Q[f]/N[f]<1/10 .
\end{equation}

\subsection{Independent direct-square certificate}
For a sharper bound and a different enclosure of cancellation,
partition $[0,11]$ into 1100 cells of width $1/100$. Enclose
$\sqrt6$ as above with $S=10^{14}$ and use the corresponding
$[u_-,u_+]$ and $[h_-,h_+]$ on each cell.
Obtain intervals for $\beta=-5h/2$, $1-2h$, and $1+h/2$.
Multiplication of real intervals uses the minimum and maximum
of the four endpoint products. Subtract and add these products
to the interval for $\beta$ to bound $X,Y$. If $I=[I_-,I_+]$,
then $\max(I_-^2,I_+^2)$ bounds every square on $I$.
Let $A$ be $4/5$ times the sum of these two square maxima.
This does not subtract separately integrated positive and
negative terms.

Independently bound the Gaussian by reciprocal positive Taylor
sums. Put $t=x^2/64$ and
\[
 P=\sum_{j=0}^{12}\frac{t^j}{j!},\qquad
 R=\frac{t^{13}}{13!(1-t/14)},\qquad 0\le t\le121/64<14.
\]
Every ratio of consecutive tail terms is at most $t/14$,
so $P\le e^t\le P+R$. Enclose $e^{-t}$ by $1/(P+R),1/P$;
outward rational rounding to the grid $10^{-15}$ and four
outward squarings bound $\rho(x)$.
Write $J_k(l,r)=(r^{k+1}-l^{k+1})/(k+1)$.
The numerator and denominator cell bounds are respectively
\[
 \rho_+(l)\left(\frac{25J_6(l,r)}{4(1+l^2)^4}
                 +A J_2(l,r)\right),\qquad
 \rho_-(r)(1+h_-^2)J_4(l,r).
\]
Bare radial powers are integrated exactly here, unlike the first
certificate. Sum with outward cell rounding.

For $r\ge11$, the bounds
$|\beta|\le25/8$, $u\le5/3$,
$\max(|\alpha|,|\alpha+\beta|)\le13/8$ imply
\[
 \tfrac45(X^2+Y^2)
 \le\tfrac85\left(\tfrac{25}8+\tfrac53\tfrac{13}8\right)^2<55 .
\]
The radial derivative term is again less than one. Set $s=r-11$,
$k=11/2$. Then $\rho(r)<2^{-30}e^{-ks}$, so the analytic
numerator tail is bounded by
\[
 2^{-30}\left(\frac{1+55\cdot121}{k}
              +\frac{110\cdot11}{k^2}+\frac{110}{k^3}\right).
\]
Rounding outward and including this tail gives the exact
inequalities
\begin{equation}\label{cert2}
 Q[f]\le\frac{439825174810371}{10^{14}},\qquad
 N[f]\ge\frac{370997992987123}{8\cdot10^{12}}.
\end{equation}
In particular $200$ times the numerator upper bound is strictly
less than $19$ times the denominator lower bound. Both
certificates include the infinite tail; they certify a variational
upper bound in the actual full domain. No eigenvalue shooting or
finite-radius spectral approximation is required.

\section{Decay consequence and scope}
By \eqref{cert2}, the Rayleigh principle and compact resolvent
give an actual eigenfield whose eigenvalue is
$0<\lambda_{\rm def}<19/200$. On that eigenfield the semigroup
norm is multiplied by $e^{-s\lambda_{\rm def}}$.
The ratio to $e^{-s/8}$ diverges with $s$, proving the claimed
failure of the uniform estimate and completing Theorem \ref{main}.

For the particular scalar potential in \eqref{evol}, the
nonautonomous scalar multiple commutes with $H$. Starting at
$\tau_0$, its exact linear propagator is
\[
 \exp\!\big(\lambda v_*^2(e^{-\tau_0}-e^{-\tau})\big)
      e^{-(\tau-\tau_0)H}.
\]
The extra factor is bounded above and away from zero for fixed
$\lambda v_*^2,\tau_0$ and $\tau\ge\tau_0$. In particular it
does not repair the failed decay exponent.

Greilhuber--Wallauch \cite{gw} concern pure Yang--Mills
adjoint-valued one-forms, and their Theorem 1.1 identifies
nonpositive eigenvalues there. The present conclusion neither
contradicts that theorem nor compares two numerical global gaps.
Likewise the estimate for the specified adjoint angular sector in \cite{linadjoint} does
not transfer to this defining scalar form. We have established
only the strict below-threshold result for the full defining
scalar isotype at zero background Higgs. The exact value of the
bottom, other isotypes, a coupled nonlinear instability or
stability theorem, and singularity suppression remain beyond
this argument.

\paragraph{Reproducibility.}
The two included scripts \texttt{verify\_higgs\_trial.py} and\newline
\texttt{independent\_square\_certificate.py}, with their recorded
outputs, reproduce \eqref{cert1} and \eqref{cert2} in Python 3
using only its standard library. No private input, external
network, or special numerical software is required.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research and manuscript preparation.

\end{document}